\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\usepackage{xstring}
\newcommand{\rev}{4724ca048a6866a26f6135bd4e0f3f0eeb1005d8e016b59b5c2a033a7bcd401a}

\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\rg}[1]{[#1]}
\newcommand{\Pc}{\mathcal P}
\newcommand{\Dg}[2]{\Delta_{#1}(#2)}
\newcommand{\dg}[1]{\delta_{#1}}
\newcommand{\Hyp}[1]{(\mathrm{H}_{#1})}
\newcommand{\Euc}[2]{(\mathrm{E}^{#1}_{#2})}
\DeclareMathOperator{\rank}{rank}

\title{Attachment principle for spectral placement prices and, conditionally, spectral metrics that need not embed in $L^1$}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Attachment of spectral prices and spectral metrics outside $L^1$}

\hypersetup{
  pdftitle={Attachment principle for spectral placement prices and, conditionally, spectral metrics that need not embed in L1},
  pdfauthor={Yifeng Li},
  pdfsubject={Spectral placement prices over a field assign prices, through the asymptotic spectrum, to tensors whose indices are placed in a metric space. We prove an attachment principle that glues a copy of a subset to a finite space with such prices at one point. If complete geodesic spaces with such prices are CAT(0), metrics on ten, five and seven points that are not of negative type, not in L1 and not in l2-products of trees are realised with them; if the Euclidean space of one dimension more than a Euclidean spine also carries them, so are the bounded pieces of books with any number of pages over that spine. All statements are proved in Lean 4.},
  pdfkeywords={asymptotic spectrum of tensors, spectral placement prices, CAT(0) spaces, Euclidean books, negative type, L1 embeddings, products of trees, formal verification}
}

\setlist[enumerate]{label=(\alph*),align=left}

\begin{document}
\maketitle

\begin{abstract}
Spectral placement prices over a field assign prices, through the asymptotic spectrum, to
tensors whose indices are placed in a metric space. We prove an attachment principle that glues a
copy of a subset to a finite space with such prices at one point. If complete geodesic spaces with
such prices are CAT(0), metrics on ten, five and seven points that are not of negative type, not
in $L^1$ and not in $\ell_2$-products of trees are realised with them; if the Euclidean space of
one dimension more than a Euclidean spine also carries them, so are the bounded pieces of books
with any number of pages over that spine. All statements are proved in Lean~4.
\end{abstract}


This note registers the theorems of batches \texttt{B0008} and \texttt{B0020} of
\cite{clarelab2026math}. They concern metric spaces on which tensors with placed indices carry
spectral prices. Each theorem below states exactly what its Lean statement states.

\section{Statements}\label{sec:statements}

For $n\in\N$ we write $\rg n=\{j\in\N : j<n\}$. As in the Lean statements, fields, metric spaces and
finite index sets lie in the universe \texttt{Type} of Lean, and $\log_20=0$.

\emph{Tensors.} Let $K$ be a field and $I$ a finite set. A tensor $T$ on $I$ over $K$ consists of
finite sets $L_i$ for $i\in I$, its legs, and coefficients $T\colon\prod_{i\in I}L_i\to K$; it is
zero if all its coefficients vanish. A tensor $S$ with legs $L'_i$ is a restriction of $T$ if there
are matrices $M_i\in K^{L'_i\times L_i}$ with $S(x)=\sum_{a}T(a)\prod_{i\in I}M_i(x_i,a_i)$ for
all $x$. The direct sum uses the disjoint union $L_i\sqcup L'_i$ of the legs at every site and the
tensor product their product; the unit has one-point legs and coefficient $1$. For $q\in\N$,
$\Dg Iq$ is the tensor with legs $\rg q$ and coefficient $1$ at the constant families $(a,\dots,a)$
and $0$ elsewhere. For a map $\sigma\colon I\to J$ to a finite set $J$, the grouped tensor
$T^\sigma$ on $J$ has at $j$ the leg $\prod_{\sigma(i)=j}L_i$, a one-point set if no $i$ maps to
$j$, and at $y=\bigl((y_{j,i})_{\sigma(i)=j}\bigr)_{j\in J}$ the coefficient
$T\bigl((y_{\sigma(i),i})_{i\in I}\bigr)$.
A \emph{spectral point} on $I$ is a map $\varphi$ from tensors on $I$ to $[0,\infty)$ that is
constant on classes of mutual restriction, with $\varphi(0)=0$, $\varphi(1)=1$,
$\varphi(S\oplus T)=\varphi(S)+\varphi(T)$, $\varphi(S\otimes T)=\varphi(S)\varphi(T)$ and
$\varphi(S)\le\varphi(T)$ whenever $S$ is a restriction of $T$.

\emph{Spectral placement prices.} Let $X$ be a metric space. Spectral placement prices $\Pc$ over $K$
on $X$ assign a real number $\Pc(T;x)$ to every finite set $I$, tensor $T$ on $I$ over $K$ and map
$x\colon I\to X$, such that: $\Pc(T;x)=0$ if $T$ is zero or $x$ is constant;
$\Pc(T;x\circ\sigma)=\Pc(T^\sigma;x)$ for $\sigma\colon I\to J$ and $x\colon J\to X$;
$\Pc(\Dg{\rg2}2;x)=d(x_0,x_1)$; $\card{\Pc(T;x)-\Pc(T;y)}\le\sum_{i}d(x_i,y_i)\log_2\card{L_i}$;
$d(x_i,x_j)\le\Pc(\Dg I2;x)$ for all $i,j\in I$; and for every injective $x\colon I\to X$ with
$\card I\ge2$ there is a spectral point $\varphi$ on $I$ with
$\Pc(T;x)=\Pc(\Dg I2;x)\log_2\varphi(T)$ for every nonzero $T$. For a finite $S\subseteq X$ let
$\dg{\Pc}(S)$ be $\Pc(\Dg{\rg{\card S}}2;x)$ for a bijection $x\colon\rg{\card S}\to S$ fixed by
Lean, and $\dg\Pc(\emptyset)=0$. A \emph{price embedding} of $(X,\Pc)$ in $(X',\Pc')$ is an isometry
$e\colon X\to X'$ with $\Pc'(T;e\circ p)=\Pc(T;p)$ for all $I$, $T$ and $p\colon I\to X$. A
function $D\colon\rg n\times\rg n\to\R$ is \emph{realised with spectral prices over $K$} if there
are a metric space $Y$ with spectral placement prices over $K$ and points $y_0,\dots,y_{n-1}\in Y$
with $d(y_i,y_j)=D(i,j)$ for all $i,j$.

\emph{Hypotheses.} A segment from $x$ to $y$ is a map $\gamma$ with $\gamma(0)=x$, $\gamma(1)=y$ and
$d(\gamma(s),\gamma(t))=\card{s-t}\,d(x,y)$ for $s,t\in[0,1]$; a metric space is geodesic if any two
of its points are joined by a segment, and CAT(0) if any two points $x,y$ are joined by a segment
$\gamma$ with
$d(z,\gamma(t))^2\le(1-t)\,d(z,x)^2+t\,d(z,y)^2-t(1-t)\,d(x,y)^2$ for all $z$ and $t\in[0,1]$.
Let $\Hyp K$ say that every complete geodesic metric space with spectral placement prices over $K$
is CAT(0), and $\Euc nK$ that $\R^n$ with the Euclidean metric carries spectral placement prices
over $K$.

\begin{theorem}[Attachment principle for spectral placement prices]\label{thm:attach}
Let $K$ be a field, $X$ a finite metric space with spectral placement prices $\Pc$ over $K$,
$u\in X$, $Y_0\subseteq C\subseteq X$ with $u\notin C$, and $\lambda\ge0$ real. There are a finite
metric space $X'$ with spectral placement prices $\Pc'$ over $K$, a price embedding $e$ of
$(X,\Pc)$ in $(X',\Pc')$ and maps $j,w\colon X\to X'$ such that $j(u)=e(u)$,
$\Pc'(T;j\circ p)=\Pc(T;p)$ for every finite set $I$, tensor $T$ on $I$ and $p\colon I\to C\cup\{u\}$,
\[
  \dg{\Pc'}\bigl(e(X)\cup j(C)\bigr)=\dg\Pc(X)+\frac{\dg\Pc(C\cup\{u\})}{\lambda+1},
\]
and for every $y\in Y_0$
\[
  d\bigl(w(y),e(u)\bigr)=\frac{\lambda\,d(u,y)}{\lambda+1},\qquad
  d\bigl(w(y),e(y)\bigr)=d\bigl(w(y),j(y)\bigr)=\frac{d(u,y)}{\lambda+1}.
\]
\end{theorem}

\begin{theorem}[Conditionally, books with any number of pages are spectral]\label{thm:books}
Let $K$ be a field and $n,m\in\N$. If $\Euc{n+1}K$ and $\Hyp K$ hold, there are a metric space $Y$
with spectral placement prices over $K$ and points $f(i,h,x)\in Y$ for $i\in\rg m$, $h\in[0,1]$
and $x\in[-1,1]^n$ such that
\[
  d\bigl(f(i,h,x),f(i',h',x')\bigr)=
  \begin{cases}
    \sqrt{\lVert x-x'\rVert^2+(h-h')^2} & \text{if } i=i',\\
    \sqrt{\lVert x-x'\rVert^2+(h+h')^2} & \text{if } i\ne i',
  \end{cases}
\]
where $\lVert\cdot\rVert$ is the Euclidean norm.
\end{theorem}

A function $D\colon\rg n\times\rg n\to\R$ is of \emph{negative type} if
$\sum_{i,j}b_ib_jD(i,j)\le0$ for all $b\in\R^n$ with $\sum_ib_i=0$.

\begin{theorem}[Conditionally, spectral metrics need not be of negative type]\label{thm:negtype}
Let $D$ on $\rg{10}$ be given by $D(i,i)=0$, $D(i,j)=2$ for distinct $i,j<8$ and $D(i,j)=2/\sqrt3$
for $i\ne j$ otherwise. For every field $K$ with $\Hyp K$, $D$ is realised with spectral prices
over $K$, and $D$ is not of negative type.
\end{theorem}

\begin{theorem}[Conditionally, spectral metrics need not embed in $L^1$]\label{thm:l1}
Let $D$ on $\rg5$ be given by $D(i,i)=0$, $D(i,j)=2$ for distinct $i,j<3$, $D(3,4)=D(4,3)=1$
and $D(i,j)=\sqrt5/2$ for $i<3\le j$ or $j<3\le i$. For every field $K$ with $\Hyp K$, $D$ is
realised with spectral prices over $K$, and for no measure space $(\Omega,\mu)$ are there
$f_0,\dots,f_4\in L^1(\mu)$ with $\lVert f_i-f_j\rVert_1=D(i,j)$ for all $i,j$.
\end{theorem}

A pseudometric space $T$ satisfies the four-point condition if
$d(x,y)+d(z,w)\le\max\bigl(d(x,z)+d(y,w),\,d(x,w)+d(y,z)\bigr)$ for all $x,y,z,w\in T$.

\begin{theorem}[Conditionally, spectral metrics need not embed in $\ell_2$-products of trees]\label{thm:trees}
Let $D$ on $\rg7$ be given by $D(i,i)=0$, $D(0,i)=D(i,0)=1$ for $1\le i\le6$, and for distinct
$i,j\in\{1,\dots,6\}$ by $D(i,j)=\sqrt2$ if $\{i,j\}$ is one of $\{1,2\}$, $\{1,4\}$, $\{1,6\}$,
$\{2,3\}$, $\{2,5\}$, $\{3,4\}$, $\{5,6\}$ and $D(i,j)=2$ otherwise. For every field $K$ with
$\Hyp K$, $D$ is realised with spectral prices over $K$, and there are no family
$(T_k)_{k\in\iota}$ of pseudometric spaces satisfying the four-point condition and points
$f_k(i)\in T_k$ for $k\in\iota$, $i\in\rg7$ such that, for all $i,j$, the family
$\bigl(d(f_k(i),f_k(j))^2\bigr)_{k\in\iota}$ is summable with sum $D(i,j)^2$.
\end{theorem}

In \cref{thm:l1,thm:trees} the measure spaces and the families lie in an arbitrary universe of Lean.

\begin{theorem}[Conditionally, five binary matrices are spectral]\label{thm:rank}
Let $A_0,\dots,A_4$ be the $2\times2$ matrices
$0$, $\bigl(\begin{smallmatrix}1&0\\0&1\end{smallmatrix}\bigr)$,
$\bigl(\begin{smallmatrix}1&0\\0&0\end{smallmatrix}\bigr)$,
$\bigl(\begin{smallmatrix}0&0\\0&1\end{smallmatrix}\bigr)$,
$\bigl(\begin{smallmatrix}1&1\\0&0\end{smallmatrix}\bigr)$ over $\F_2$. For every field $K$ with
$\Euc3K$ and $\Hyp K$, the function $D(i,j)=\sqrt{\rank(A_i-A_j)}$ on $\rg5$ is realised with
spectral prices over $K$.
\end{theorem}

\section{Earlier work}\label{sec:earlier}

The tensor prices above are those of \cite{OAIEuclid}, in the Lean form of \cite{OAIrepo}, from
which both batches take them. \cite[Theorem~1.2, p.~3]{OAIEuclid} states that over every field
there is a spectral flat of every positive finite dimension, and \cite[Theorem~4.3,
p.~21]{OAIEuclid} that every complete geodesic spectral space is CAT(0).

\emph{\Cref{thm:attach}.} \cite[Theorem~10.1, p.~21]{GrenfellGluing} glues two pointed spectral
spaces at their marked points with a price system that preserves every tensor price on each space
and gives a shared bit on a finite set the sum of the prices of its two projections. New are the
parameter $\lambda$, which divides the contribution of the attached copy to the diagonal price by
$\lambda+1$, and the points $w(y)$.

\emph{\Cref{thm:books}.} The theorem \texttt{exists\_book\_prices\_of\_flat} in
\path{lean/OAI/LinearAlgebra/SpectralBooks/SpectralBookTheorem.lean} of \cite{OAIrepo} at commit
\texttt{d8a83e95} gives, from spectral placement prices on a Euclidean space with one coordinate
more than the spine and the hypothesis $\Hyp K$, spectral placement prices on the book with three
pages over a Euclidean spine. New is the book with any number $m$ of pages, on heights in $[0,1]$
and spine points in $[-1,1]^n$.

\emph{\Cref{thm:negtype,thm:l1,thm:trees}.} They replace the theorems \texttt{R0027},
\texttt{R0028} and \texttt{R0029} of batch \texttt{B0008}, which also assume $\Euc2K$. Batch
\texttt{B0020} removes that assumption with the theorem \texttt{OAI.Hierarchy.HasSpectralFlat.plane}
of \cite{OAIrepo} at commit \texttt{92b516ef}, which gives spectral placement prices on the
Euclidean plane over every field. New are the three metrics with their realisations and
obstructions.

\emph{\Cref{thm:rank}.} New is the realisation of the rank metric on the five matrices.

\section{Lean}\label{sec:lean}

{\raggedright The formal proofs are in the directories \path{batches/B0008} and \path{batches/B0020}
of \cite{clarelab2026math}; both were last changed at commit
\href{https://github.com/clareLab/math/tree/\rev/batches}{\texttt{\rev}}. Spectral placement prices
are \texttt{OAI.LinearAlgebra.SpectralBooks.SpectralPlacementPrices}, from an unmodified subset of
\cite{OAIrepo} at commit \texttt{d8a83e95} in \path{batches/B0008/OAI}; batch \texttt{B0020} takes
the same definition from the copy of \cite{OAIrepo} at commit \texttt{92b516ef} that it fetches when
it is first built. The file
\path{batches/B0008/B0008/Statements/Basic.lean} defines the hypotheses $\Euc nK$ and $\Hyp K$ as
\texttt{B0008.Statements.EuclideanSpectral} and \texttt{B0008.Statements.GeodesicSpectralCATZero};
the files \path{Attachment.lean}, \path{Books.lean} and \path{Rank.lean} of that directory define
the statements of \cref{thm:attach,thm:books,thm:rank} as \texttt{B0008.Statements.Attachment},
\texttt{B0008.Statements.ManyPageBooks} and \texttt{B0008.Statements.RankFivePoint}, and
\path{batches/B0020/B0020/Statements/Main.lean} defines those of \cref{thm:negtype,thm:l1,thm:trees}
as \texttt{B0020.Statements.NotNegativeType}, \texttt{B0020.Statements.NotL1} and
\texttt{B0020.Statements.NotTreeProduct}, and also repeats $\Hyp K$ as
\texttt{B0020.Statements.GeodesicSpectralCATZero}. The file \path{batches/B0008/B0008/Verify.lean} proves
the theorems \texttt{B0008.R0025}, \texttt{B0008.R0026} and \texttt{B0008.R0030}, together with the
replaced \texttt{B0008.R0027}, \texttt{B0008.R0028} and \texttt{B0008.R0029}, and
\path{batches/B0020/B0020/Verify.lean} proves \texttt{B0020.R0056}, \texttt{B0020.R0057} and
\texttt{B0020.R0058}; each file prints the axioms of its theorems. The directory
\path{batches/B0020/B0008} holds unchanged copies of files of batch \texttt{B0008}. Both
batches are built with Lean~4 version~4.34.1 and Mathlib at commit
\texttt{d13f23b723b8a846827a245b89c10fc7d3f11612}.\par}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

@misc{clarelab2026math,
  author    = {{clareLab}},
  shortauthor = {{ClareLab}},
  title     = {{clareLab/math}},
  howpublished = {GitHub repository, commit 4724ca04},
  year      = {2026},
  url       = {https://github.com/clareLab/math}
}

@misc{OAIEuclid,
  author    = {{OpenAI}},
  title     = {Euclidean Geometry in the Asymptotic Spectrum of Tensors},
  howpublished = {Preprint},
  date      = {2026-11-24},
  url       = {https://github.com/openai/math/tree/d8a83e95f2784780115951f4e26343f0de305676/preprints/Euclidean-geometry-in-the-asymptotic-spectrum-of-tensors-November-24-2026}
}

@misc{OAIrepo,
  author    = {{OpenAI}},
  title     = {{openai/math}},
  howpublished = {GitHub repository, commits d8a83e95 and 92b516ef},
  year      = {2026},
  url       = {https://github.com/openai/math}
}

@misc{GrenfellGluing,
  author    = {Grenfell, Mack},
  title     = {Shared-Label Prices in the Asymptotic Spectrum of Tensors: Tree Minima, Point Gluing and the Four-Site Boundary},
  howpublished = {Manuscript},
  date      = {2026-12-16},
  url       = {https://github.com/macklpgr/shared-label-prices/blob/17e99620a7ebd7129174dffd065ee2f1da740adf/paper/main.pdf}
}

\end{document}